\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage{ifpdf,ifxetex}
\newif\ifpaperpdf
\ifpdf\paperpdftrue\fi
\ifxetex\paperpdftrue\fi
\ifpaperpdf
  \usepackage[T1]{fontenc}
\fi
\usepackage{amsmath,amssymb,amsthm}
\ifpaperpdf
  \usepackage[sc]{mathpazo}
  \usepackage{microtype,xcolor}
\fi
\usepackage{fancyhdr,titlesec}
\ifpaperpdf
  \definecolor{navy}{RGB}{25,55,79}
  \definecolor{greenink}{RGB}{12,94,96}
  \usepackage[colorlinks=true,citecolor=greenink,linkcolor=greenink,urlcolor=greenink,
    pdftitle={Supercongruences for two truncations of a Ramanujan-type sum},
    pdfauthor={Zhi-Hong Sun},
    pdfsubject={Supercongruences by interpolation at odd squares}]{hyperref}
\else
  \providecommand{\color}[1]{}
  \providecommand{\href}[2]{#2}
  \makeatletter
  \newcommand{\DVIbibnumber}[2]{%
    \@ifundefined{b@#1}{\@namedef{b@#1}{#2}}{}}
  \newcommand{\DVIrefnumber}[2]{%
    \@ifundefined{r@#1}{\@namedef{r@#1}{{#2}{}{}{}{}}}{}}
  \AtBeginDocument{%
    \DVIbibnumber{GZ0}{1}\DVIbibnumber{GZ}{2}%
    \DVIbibnumber{SunU}{3}\DVIbibnumber{ZHS}{4}%
    \DVIbibnumber{ZWS}{5}\DVIbibnumber{Harm}{6}%
    \DVIrefnumber{values}{1}\DVIrefnumber{mainthm}{1}%
    \DVIrefnumber{intro}{1}\DVIrefnumber{termsec}{2}\DVIrefnumber{interp}{3}%
    \DVIrefnumber{halfsec}{4}\DVIrefnumber{pairs}{5}\DVIrefnumber{harmonic}{6}%
    \DVIrefnumber{powers}{7}\DVIrefnumber{harmoniccor}{8}%
    \DVIrefnumber{halfmain}{1}\DVIrefnumber{main}{2}\DVIrefnumber{tail}{3}%
    \DVIrefnumber{terminating}{4}\DVIrefnumber{tel}{5}%
    \DVIrefnumber{interpolation}{6}\DVIrefnumber{ratio}{7}%
    \DVIrefnumber{halfexact}{8}\DVIrefnumber{halfred}{9}%
    \DVIrefnumber{weights}{10}\DVIrefnumber{local}{11}\DVIrefnumber{paired}{12}%
    \DVIrefnumber{bernoulli}{13}\DVIrefnumber{twoH}{14}%
    \DVIrefnumber{power}{15}\DVIrefnumber{reduction}{16}%
    \DVIrefnumber{Whalf}{17}\DVIrefnumber{Wfull}{18}\DVIrefnumber{relation}{19}%
  }
  \makeatother
\fi
\fancypagestyle{first}{\fancyhead{}}
\titleformat{\section}{\large\bfseries\color{navy}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{10pt}{5pt}
\newtheoremstyle{plainresult}{6pt}{6pt}{\normalfont}{}{\bfseries\color{greenink}}{.}{.5em}{}
\theoremstyle{plainresult}
\newtheorem{thm}{Theorem}
\newtheorem{cor}{Corollary}
\newtheorem{lem}{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\eps}{\varepsilon}
\newcommand{\half}{\tfrac12}
\newcommand{\Htwo}[1]{H^{(2)}_{#1}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\head}[1]{\par\addvspace{5pt}\noindent\textbf{\color{greenink}#1.}\enspace}
\title{Supercongruences for two truncations of a Ramanujan-type sum}
\author{Zhi-Hong Sun}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\color{navy}\parbox{\ifpaperpdf.69\else.76\fi\linewidth}{\centering\@title\par}\par}
    \vspace{5pt}
    {\large\@author\par}
  \end{center}}
\makeatother

\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\widowpenalty=8000 \clubpenalty=8000
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\maketitle
\thispagestyle{first}

\begin{abstract}
For a prime \(p>3\), consider the two partial sums of
\(\sum_{k\ge0}{(8k+1)}\binom{2k}{k}^{2}\binom{4k}{2k}/48^{2k}\)
ending at \(k=(p-1)/2\) and \(k=p-1\).
Guo and Zudilin proved that both sums are congruent to
\(\bigl(\frac{-3}{p}\bigr)p\) modulo \(p^3\).
Using a terminating identity and Lagrange interpolation at odd
squares, we show that the corrections modulo \(p^4\) are
\(p^3U_{p-3}/6\) and \(-5p^3U_{p-3}/4\), respectively, where
\((U_n)\) is the integer sequence introduced by Z.-H.~Sun.
The terms with \((p+1)/2\le k<p\) therefore contribute
\(-17p^3U_{p-3}/12\) modulo \(p^4\).
We extend these formulas to prime powers, sharpening a conjecture
of Z.-W.~Sun on the tail of the sum by one power of \(p\).
We also show that the two congruences modulo \(p^4\) are equivalent
to two of his conjectured congruences involving harmonic numbers.
\end{abstract}

{\small\noindent\textit{Keywords.} Supercongruences, binomial coefficients,
Lagrange interpolation, harmonic numbers.\par}
{\small\noindent\textit{2020 Mathematics Subject Classification.} 11A07, 11B65, 11B68.\par}

\section{Introduction}\label{intro}
We study two truncations of Ramanujan's series
\(\sum_{k=0}^{\infty} b_k=2\sqrt{3}/\pi\)
\cite[(1)]{GZ0}. For \(N\ge1\), write
\[
 b_k=(8k+1)\frac{\binom{2k}{k}^{2}\binom{4k}{2k}}{48^{2k}},
 \qquad S_N=\sum_{k=0}^{N-1}b_k,\qquad
 R_N=\sum_{k=0}^{(N-1)/2}b_k\quad(N\text{ odd}).
\]
Let \(p>3\) be a prime. Write \(\chi(m)=\leg{m}{3}\) and
\(\eps=\chi(p)=(\frac{-3}{p})\), where the last equality follows
from quadratic reciprocity. We work in \(\Z_{(p)}\), the ring of
rational numbers whose denominators are prime to \(p\), and
write \(v_p\) for the valuation normalized by \(v_p(p)=1\).

Guo and Zudilin \cite[(2), (3)]{GZ0} proved that
\(R_p\equiv S_p\equiv\eps p\pmod{p^3}\).
Although the terms with \((p+1)/2\le k<p\) need not vanish
individually modulo \(p^3\), their sum does. To determine that sum
modulo \(p^4\), we compute the cubic correction for each truncation.
Both corrections involve the sequence \((U_n)_{n\ge0}\)
of Z.-H.~Sun \cite{SunU}, defined by \(U_0=1\) and
\[
 U_{2n-1}=0,\qquad U_{2n}=-2\sum_{j=0}^{n-1}\binom{2n}{2j}U_{2j}
 \qquad(n\ge1).
\]

\begin{thm}\label{mainthm}
For every prime \(p>3\), we have
\begin{align}
 R_p=\sum_{k=0}^{(p-1)/2}(8k+1)
 \frac{\binom{2k}{k}^2\binom{4k}{2k}}{48^{2k}}
 &\equiv\eps p+\frac16p^3U_{p-3}\pmod{p^4},\label{halfmain}\\
 S_p=\sum_{k=0}^{p-1}(8k+1)
 \frac{\binom{2k}{k}^2\binom{4k}{2k}}{48^{2k}}
 &\equiv\eps p-\frac54p^3U_{p-3}\pmod{p^4}.\label{main}
\end{align}
Consequently, the omitted terms satisfy
\begin{equation}
 S_p-R_p=\sum_{k=(p+1)/2}^{p-1}b_k
 \equiv-\frac{17}{12}p^3U_{p-3}\pmod{p^4}.
 \label{tail}
\end{equation}
\end{thm}

We adapt the telescoping and interpolation method of Z.-H.~Sun
\cite{ZHS}. The position of \(p^2\) among the interpolation nodes
explains the different coefficients of \(p^3U_{p-3}\). For \(R_p\),
the node \(p^2\) comes last. For \(S_p\), it lies in the middle,
and we group the remaining nodes into pairs
\((p-2s)^2,(p+2s)^2\).

Sections~\ref{termsec} and~\ref{interp} give the identities used to prove
Theorem~\ref{mainthm} in Sections~\mbox{\ref{halfsec}--\ref{harmonic}}.
In Section~\ref{powers} we extend the result to prime powers. This
proves the full-sum assertion with weight \(8k+1\) in Z.-W.~Sun's
Conjecture~5.6 \cite{ZWS} and sharpens its assertion on the tail.
In Section~\ref{harmoniccor} we prove both congruences in his
Conjecture~43 \cite{Harm} by showing that they are equivalent to
\eqref{halfmain} and \eqref{main}, respectively.

\section{A terminating identity}\label{termsec}
Write \((a)_k=\prod_{i=0}^{k-1}(a+i)\), with \((a)_0=1\), and set
\[
 T_k(y)=\frac{(\half+3y)_k(\half-3y)_k(\half)_{2k}}
 {9^k(1+y)_k(1-y)_k(2k)!}.
\]
\begin{lem}\label{values}
For every positive odd integer \(m\),
\begin{equation}
 L(m):=\sum_{k=0}^{(m-1)/2}(8k+1)T_k(m/6)=m\chi(m).
 \label{terminating}
\end{equation}
\end{lem}
\noindent
This is the \(q\to1\) limit of Guo and Zudilin \cite[Lemma~2.2]{GZ}.
We give a direct proof to make the interpolation argument self-contained.

\begin{proof}
Put \(b=\half-3y\) and define
\[
 G_k(y)=-72(2y+1)k(k-\half)(k-y)\frac{T_k(y)}{(k+b-3)_3}.
\]
As rational functions of \(y\), the summands satisfy
\begin{equation}
 (8k+1)\left(\frac{y}{y+1}T_k(y+1)-T_k(y)\right)
       =G_{k+1}(y)-G_k(y).
 \label{tel}
\end{equation}

Put \(A=k+\half+3y\) and \(B=k+b-3\). Cancelling common factors gives
\[
 \frac{y T_k(y+1)}{(y+1)T_k(y)}=\frac{(A)_3(k-y)}{(B)_3(k+1+y)},\qquad
 \frac{T_{k+1}(y)}{T_k(y)}=
 \frac{A(B+3)(k+\tfrac14)(k+\tfrac34)}
 {9((k+1)^2-y^2)(k+\half)(k+1)}.
\]
Multiplying \eqref{tel} by \((B)_3(k+1+y)/T_k(y)\) thus reduces it to
\[
\begin{aligned}
 &(8k+1)\bigl((A)_3(k-y)-(B)_3(k+1+y)\bigr)\\
 &\quad=8(2y+1)\bigl(9k(k-\half)(k-y)(k+1+y)
                 -AB(k+\tfrac14)(k+\tfrac34)\bigr),
\end{aligned}
\]
which follows by expansion.

For \(m=2j+1\) we have \(b=-j\) at \(y=m/6\).
Before specializing, cancel the potentially vanishing factors by using
\[
 \frac{(b)_k}{(k+b-3)_3}=\frac{(b-3)_k}{(b-3)_3}.
\]
The denominator on the right is nonzero at \(b=-j\), and the numerator
vanishes for \(k\ge j+4\). Thus \(G_0=G_{j+4}=0\) there. Summing
\eqref{tel} for \(0\le k\le j+3\) gives
\(L(m+6)/(m+6)=L(m)/m\), since the two sums terminate at \(j+3\)
and \(j\), respectively. The initial values
\(L(1)=1,\ L(3)=0,\ L(5)=-5\) prove \eqref{terminating}.
\end{proof}

\section{Interpolation at odd squares}\label{interp}
For any integer \(N\ge1\), even or odd, define
\[
 F_N(x)=\sum_{k=0}^{N-1}(8k+1)T_k(x/6),\qquad
 D_N(x)=\prod_{i=1}^{N-1}\left(1-\frac{x^2}{36i^2}\right).
\]
Cancelling factorials and pairing the opposite shifts gives
\[
 T_k(0)=\frac{(4k)!}{(k!)^4\,48^{2k}},\qquad
 T_k(x/6)=T_k(0)\prod_{i=1}^k
 \frac{1-x^2/(2i-1)^2}{1-x^2/(6i)^2}.
\]
Thus \(F_N(0)=S_N\), and \(D_N(x)F_N(x)=P_N(x^2)\) for a polynomial
\(P_N\in\Q[X]\) of degree at most \(N-1\). Indeed, in the \(k\)th
summand the numerator supplies \(k\) linear factors in \(x^2\), and
clearing denominators supplies \(N-1-k\) more.

Put \(m_j=2j+1\) for \(0\le j<N\).
Since \(m_j\) is odd, \(D_N(m_j)\ne0\). At \(x=m_j\)
the factor \((-j)_k\) vanishes for \(k>j\), so that
\(F_N(m_j)=L(m_j)\). Lemma~\ref{values} now gives
\(P_N(m_j^2)=D_N(m_j)m_j\chi(m_j)\).
The Lagrange coefficient at zero is
\[
 \prod_{\substack{0\le i<N\\i\ne j}}
 \frac{m_i^2}{m_i^2-m_j^2}
 =\frac{4(-1)^j(\half)_N^2}{m_j(N-1-j)!(N+j)!},
\]
since \(m_i^2-m_j^2=4(i-j)(i+j+1)\). Interpolating over \(\Q\)
before reducing modulo \(p\), we obtain the exact formula
\begin{equation}
 \frac{S_N}{N}=\sum_{j=0}^{N-1}A_{N,j}\chi(m_j)D_N(m_j),
 \qquad A_{N,j}=\frac{4(-1)^j(\half)_N^2}{N(N-1-j)!(N+j)!}.
 \label{interpolation}
\end{equation}

The adjacent weights satisfy
\begin{equation}
 \frac{A_{N,j}}{A_{N,j-1}}=\frac{j-N}{j+N}\qquad(1\le j<N).
 \label{ratio}
\end{equation}
In particular, \eqref{interpolation} applies to \(R_p=S_{(p+1)/2}\)
for both residue classes of \(p\) modulo \(4\).

\section{The half sum and the last node}\label{halfsec}
For odd \(M=2H+1\) set
\[
 E_M(x)=D_{H+1}(x)=\prod_{0<|i|\le H}\frac{6i-x}{6i},
 \qquad
 C_M=\prod_{\substack{1\le n<M\\ n\ {\rm odd}}}
 \left(1-\frac{M^2}{n^2}\right)^{-1}.
\]
Take \(N=H+1\) in \eqref{interpolation} and multiply both sides by
\((H+1)/M\). The left side becomes \(R_M/M\). For \(s=0,\ldots,H\),
the node \((M-2s)^2\) has index \(H-s\). At the last node \(M^2\) we have
\((H+1)A_{H+1,H}/M=C_M\) by the Lagrange product. Thus the weight
at \((M-2s)^2\) is
\[
 C_M\frac{A_{H+1,H-s}}{A_{H+1,H}}
 = C_M\frac{(-1)^s M!}{s!(M-s)!}.
\]
We have thus obtained the exact identity
\begin{equation}
 \frac{R_M}{M}
 =C_M\sum_{s=0}^H(-1)^s\binom Ms\chi(M-2s)E_M(M-2s).
 \label{halfexact}
\end{equation}

\head{The last node}
Put \(M=p\), \(h=(p-1)/2\), and \(\Htwo{r}=\sum_{i=1}^r i^{-2}\),
with \(\Htwo0=0\). Inversion in \(\Fp^\times\) and pairing \(i\)
with \(p-i\) give
\[
 2\Htwo h\equiv\Htwo{p-1}\equiv\sum_{i=1}^{p-1}i^2\equiv0\pmod p.
\]
The odd integers below \(p\) are \(p-2s\), \(1\le s\le h\). Hence
\[
 C_p\equiv 1+\frac{p^2}{4}\Htwo h\equiv1,\qquad
 E_p(p)\equiv1-\frac{p^2}{36}\Htwo h\equiv1\pmod{p^3}.
\]

\head{The other nodes}
Let \(1\le s\le h\) and \(m=p-2s\). We can assume \(3\nmid m\) since
\(\chi(m)=0\) otherwise. Put \(d=\eps\chi(m)\). Then \(m\equiv dp\pmod6\)
and \(i_0=(m-dp)/6\) is a nonzero integer with \(|i_0|\le h\).
As \(i\) runs over \(0<|i|\le h\), the residues \(6i\) run through
\(\Fp^\times\). Exactly one numerator factor of \(E_p(m)\) is divisible
by \(p\), namely \(6i_0-m=-dp\). The others run through
\(\Fp^\times\setminus\{-m\}\) modulo \(p\). It follows that
\[
 \frac{E_p(m)}p\equiv\frac{-d}{-m}=\frac{d}{m},\qquad
 \frac{(-1)^s}p\binom ps
 =-\frac1s\prod_{i=1}^{s-1}\left(1-\frac pi\right)
 \equiv\frac2m\pmod p.
\]
Since \(d\chi(m)=\eps\), substitution in \eqref{halfexact} gives
\begin{align}
 \frac{R_p}{p}
 &\equiv\eps+2\eps p^2
 \sum_{\substack{1\le m<p\\(m,6)=1}}\frac1{m^2}\notag\\
 &\equiv\eps-\frac{2\eps p^2}{9}
 \left(\Htwo{\lfloor p/3\rfloor}-\frac14\Htwo{\lfloor p/6\rfloor}\right)
 \pmod{p^3}.\label{halfred}
\end{align}
Indeed, the sum over all odd \(m<p\) is zero modulo \(p\).
Removing the odd multiples \(m=3n\) leaves the negative of their sum,
and the even \(n\) below \(p/3\) account for the factor \(1/4\).
Explicitly,
\[
 \sum_{\substack{1\le m<p\\ (m,6)=1}}\frac1{m^2}
 \equiv-\frac19\sum_{\substack{1\le n<p/3\\ n\ {\rm odd}}}\frac1{n^2}
 =-\frac19\left(\Htwo{\lfloor p/3\rfloor}
       -\frac14\Htwo{\lfloor p/6\rfloor}\right)\pmod p.
\]

\section{The full sum and the middle node}\label{pairs}
\head{The central coefficient}
For odd \(N=2H+1\), the middle node has \(m_H=N\). Pairing the
factors \(N/2-i,N/2+i\) in \((\half)_N\) gives
\[
 (\half)_N=(-1)^H\frac N2(H!)^2
 \prod_{i=1}^H\left(1-\frac{N^2}{4i^2}\right).
\]
Pairing \(N-i,N+i\) in the factorials of \eqref{interpolation} now gives
\begin{equation}
 A_{N,H}=\prod_{i=1}^H
 \frac{(1-N^2/(4i^2))^2}{1-N^2/i^2}
 \quad (N=2H+1).
 \label{weights}
\end{equation}

When \(N=p\), the products give
\[
 A_{p,h}\equiv1+\frac{p^2}{2}\Htwo h\equiv1,\qquad
 D_p(p)\equiv1-\frac{p^2}{36}\Htwo{p-1}\equiv1\pmod{p^3}.
\]
By \eqref{ratio} we also have \(A_{p,j}\equiv1\pmod p\) for \(0\le j<p\).
The central summand of \eqref{interpolation} is therefore
\(\eps\) modulo \(p^3\).

\head{Two factors divisible by \(p\)}
Let \(m\) be odd, \(1\le m<2p\), with \(m\ne p\).
We may omit multiples of \(3\) since then \(\chi(m)=0\).
Choose the unique \(u\in\{1,\ldots,p-1\}\) with \(6u\equiv m\pmod p\)
and write
\[
 6u-m=cp,\qquad 6(p-u)+m=(6-c)p.
\]
In the product
\(
 D_p(m)=\prod_{i=1}^{p-1}(6i-m)(6i+m)/(6i)^2
\)
these are the only two numerator factors divisible by \(p\).
After omitting \(i=u\), the residues \(6i-m\) run through
\(\Fp^\times\setminus\{-m\}\). Omitting \(i=p-u\) in the plus
product similarly leaves \(\Fp^\times\setminus\{m\}\). Thus
\begin{equation}
 \frac{D_p(m)}{p^2}\equiv-\frac{c(6-c)}{m^2}\pmod p.
 \label{local}
\end{equation}
Since \(-2<c<6\) and \(c\) is odd and prime to \(3\), we have
\(c\in\{-1,1,5\}\). The value \(-1\) occurs precisely when \(m>p\)
and \(6\mid m-p\), by taking \(u=(m-p)/6\). Hence the numerator
\(-c(6-c)\) is \(7\) in this case and \(-5\) otherwise.
We need only \(v_p(D_p(m))\ge2\). Thus the argument also covers
\(p=5,7\), when the right-hand side of \eqref{local} can vanish
modulo \(p\).

\head{The pair \(p-2s,p+2s\)}
For \(1\le s\le h\), both squared denominators in \eqref{local}
reduce to \(4s^2\). If \(3\nmid s\), one node is a multiple of \(3\)
and the other has character \(-\eps\). Its numerator is \(-5\).
If \(3\mid s\), both nodes have character \(\eps\), and their
numerators are \(-5\) and \(7\). Consequently
\[
 \frac{\chi(p-2s)D_p(p-2s)+\chi(p+2s)D_p(p+2s)}{p^2}
 \equiv
 \begin{cases}
 \frac{5\eps}{4s^2}\pmod p,&\text{if $3\nmid s$,}\\
 \frac{2\eps}{4s^2}\pmod p,&\text{if $3\mid s$.}\end{cases}
\]
The noncentral weights may be replaced by \(1\)
modulo \(p\) after the factor \(p^2\) has been extracted. Thus
\begin{align}
 \frac{S_p}{p}
 &\equiv\eps+\frac{\eps p^2}{4}
 \left(5\Htwo h-3\sum_{\substack{1\le s\le h\\3\mid s}}\frac1{s^2}\right)
 \notag\\
 &\equiv\eps-\frac{\eps p^2}{12}\Htwo{\lfloor p/6\rfloor}
 \pmod{p^3}. \label{paired}
\end{align}

\section{Completion of the proof}\label{harmonic}
For \(d=3,6\), put \(t_d=\lfloor p/d\rfloor\). Let \(j=p-2\) and
let \(B_j(x)\) denote the \(j\)th Bernoulli polynomial.
The power-sum formula used in the proof of Z.-H.~Sun's
Theorem~3.3 \cite[p.~216]{SunU} yields
\begin{equation}
 \Htwo{t_d}\equiv\sum_{i=1}^{t_d}i^{j-1}
 =\frac{B_j(t_d+1)}{j}\equiv\frac{\eps}{2}B_j(1/d)\pmod p.
 \label{bernoulli}
\end{equation}
Since \(j=p-2\) is odd and \(j>1\), we have \(B_j(0)=0\).
For \(d=3,6\), \(t_d+1\) is congruent modulo \(p\) to
\(1-1/d\) if \(\eps=1\), and to \(1/d\) if \(\eps=-1\).
The last congruence in \eqref{bernoulli} follows from \(B_j(1-x)=-B_j(x)\) and
\(j^{-1}\equiv-1/2\pmod p\).
Taking \(k=2\) in \cite[Theorem~3.3]{SunU} gives
\begin{equation}
 \Htwo{t_3}\equiv3\eps U_{p-3},\qquad
 \Htwo{t_6}\equiv15\eps U_{p-3}\pmod p.
 \label{twoH}
\end{equation}
Substituting \eqref{twoH} into \eqref{halfred} and \eqref{paired}
and using \(\eps^2=1\), we obtain
\[
 \begin{aligned}
 R_p&\equiv\eps p-\frac{2p^3}{9}\left(3-\frac{15}{4}\right)U_{p-3}
 =\eps p+\frac16p^3U_{p-3}\pmod{p^4},\\
 S_p&\equiv\eps p-\frac{15p^3}{12}U_{p-3}
 =\eps p-\frac54p^3U_{p-3}\pmod{p^4}.
 \end{aligned}
\]
Subtraction gives \eqref{tail}. All steps include \(p=5\), for which
\(t_6=0\) and \(\Htwo{t_6}=0\).\hfill\(\square\)

Comparing \eqref{bernoulli} for \(d=3\) with \eqref{twoH} gives
\(B_{p-2}(1/3)\equiv6U_{p-3}\pmod p\). Thus the coefficient
\(-5U_{p-3}/4\) in \eqref{main} agrees modulo \(p\) with
\(-5B_{p-2}(1/3)/24\) in \cite[Conjecture~5.6]{ZWS}.
We use the same conversion in Section~\ref{harmoniccor}.

\section{Truncations at prime powers}\label{powers}

\begin{cor}
For any prime \(p>3\) and integer \(a\ge1\), we have
\begin{equation}
 \frac{R_{p^a}}{p^a}\equiv\eps^a+\frac16\eps^{a-1}p^2U_{p-3},\qquad
 \frac{S_{p^a}}{p^a}\equiv\eps^a-\frac54\eps^{a-1}p^2U_{p-3}
 \pmod{p^3}.
 \label{power}
\end{equation}
\end{cor}
\noindent
The second congruence in \eqref{power} proves the full-sum
assertion with weight \(8k+1\) in \cite[Conjecture~5.6]{ZWS}.
Subtracting the first congruence from the second gives
\[
 \frac{S_{p^a}-R_{p^a}}{p^a}
 \equiv -\frac{17}{12}\eps^{a-1}p^2U_{p-3}\pmod{p^3}.
\]
This sharpens the last assertion of that conjecture by one power of \(p\).
In particular, \(S_{17^a}\equiv R_{17^a}\pmod{17^{a+3}}\) for every
\(a\ge1\).

\begin{proof}
For \(X=R\) or \(S\), put \(Y_r=X_{p^r}/p^r\).
Guo and Zudilin \cite[(1.4), (1.5)]{GZ} proved that
\[
 X_{p^r}\equiv\eps p X_{p^{r-1}}\pmod{p^{3r}}\qquad(r\ge2).
\]
Dividing by \(p^r\) gives \(Y_r\equiv\eps Y_{r-1}\pmod{p^{2r}}\).
Since \(2r\ge4\), iteration gives
\begin{equation}
 \frac{X_{p^a}}{p^a}\equiv\eps^{a-1}\frac{X_p}{p}\pmod{p^4}.
 \label{reduction}
\end{equation}
For \(a=1\) this is an equality. Substituting \eqref{halfmain}
and \eqref{main} after division by \(p\) gives \eqref{power}.
\end{proof}

\begin{proof}[Direct proof of \eqref{reduction} by interpolation]
Assume \(a\ge2\) and put \(N=p^a\), \(q=p^{a-1}\),
\(H=(N-1)/2\) and \(h=(p-1)/2\).
We compare the terms of \eqref{halfexact} and \eqref{interpolation}
at \(N\) with those at \(p\).

\head{Pairing the factors}
Pair the indices \(i\) and \(-i\) in \(E_N(m)\) to obtain
\[
 E_N(m)=\prod_{i=1}^{H}\left(1-\frac{m^2}{36i^2}\right),\qquad
 D_N(m)=\prod_{i=1}^{N-1}\left(1-\frac{m^2}{36i^2}\right).
\]
For \(q\nmid i\) we have \(v_p(N/i)\ge2\) and, if \(p\nmid r\),
\(v_p(qr/i)\ge1\). Each quadratic factor with \(q\nmid i\)
is therefore \(1\) modulo \(p^4\) for \(m=N\) and \(1\) modulo
\(p^2\) for \(m=qr\). For \(q\mid i\), writing \(i=qj\) gives
exactly the corresponding factors at \(p\), since
\(\lfloor H/q\rfloor=h\) and \(\lfloor(N-1)/q\rfloor=p-1\).

\head{The node \(m=N\)}
Since \(q\) is odd, the odd multiples of \(q\) below \(N\) are
precisely \(qj\) with \(j\) odd and \(1\le j<p\).
Moreover, \(1-N^2/i^2\) is a unit for \(1\le i<N\), since
\(v_p(i)<a\). Thus the same comparison applies to \(C_N\) and
\eqref{weights}. Modulo \(p^4\) we obtain
\[
 C_N\equiv C_p,\quad E_N(N)\equiv E_p(p),\quad
 A_{N,H}\equiv A_{p,h},\quad D_N(N)\equiv D_p(p).
\]
Since \(\chi(N)=\eps^{a-1}\chi(p)\), the terms at \(m=N\)
are \(\eps^{a-1}\) times the corresponding terms at \(m=p\)
modulo \(p^4\).

\head{The other nodes}
For any other node \(m\), let \(v=v_p(m)<a\). We claim that
\[
 v_p(E_N(m))\ge a-v,\qquad v_p(D_N(m))\ge 2(a-v).
\]
To count factors divisible by powers of \(p\), split the quadratic
factors back into linear factors and write each product as
\(\prod_i\frac{6i-m}{6i}\).
The product \(E_N\) uses the index interval \([-H,H]\) with zero removed.
The product \(D_N\) uses two intervals, \([0,N-1]\) and \([1-N,0]\),
each with zero removed. Before removal, \(6i\equiv m\pmod{p^t}\)
has \(N/p^t\) solutions per interval for \(1\le t\le a\).
Removing zero leaves one more numerator factor than denominator factor
divisible by \(p^t\) exactly when \(t>v\). Higher powers occur only in
the numerator.

In \eqref{halfexact}, \(m=N-2s\) gives \(v_p(s)=v\) and
\[
 (-1)^s\binom Ns=-\frac Ns\prod_{i=1}^{s-1}(1-N/i),
 \qquad v_p\binom Ns=a-v.
\]
In \eqref{interpolation} all weights are units because \(A_{N,H}\)
is a unit and \(v_p(j)<a\) in \eqref{ratio}.
In either sum the term indexed by \(m\) has valuation at least \(2(a-v)\).
It vanishes modulo \(p^4\) if \(v\le a-2\).

\head{Reduction to the nodes at \(p\)}
The remaining nodes are \(m=qr\), with \(r\) odd, \(r\ne p\),
and \(1\le r<p\) or \(1\le r<2p\) for the half or full sum, respectively.
By the quadratic factor comparison above, \(E_N(qr)\) and \(D_N(qr)\)
are \(E_p(r)\) and \(D_p(r)\), respectively, multiplied by units
congruent to \(1\) modulo \(p^2\).
For the half sum, \(s=q\ell\) with \(\ell=(p-r)/2\). The same
separation of indices gives
\[
 (-1)^{q\ell}\binom{N}{q\ell}
 =(-1)^\ell\binom p\ell
   \prod_{\substack{1\le i<q\ell\\q\nmid i}}(1-N/i),
\]
where the extra product is again \(1\) modulo \(p^2\).
For the full sum, write \(j=qj'+(q-1)/2\), so \(r=2j'+1\).
In moving from \(H=qh+(q-1)/2\) to \(j\) by \eqref{ratio}, the steps
at multiples of \(q\) give precisely the steps from \(h\) to \(j'\).
For every other step, indexed by \(i\) with \(q\nmid i\), we have
\[
 \frac{i-N}{i+N}=1-\frac{2N}{i+N}\equiv1\pmod{p^2},
\]
since \(v_p(i+N)=v_p(i)\le a-2\). The same holds for the reciprocal
when we move to the left. Each term with \(m=qr\) is divisible by \(p^2\), so the extra
factors leave it unchanged modulo \(p^4\).
Since \(\chi(qr)=\eps^{a-1}\chi(r)\), this proves~\eqref{reduction}.
\end{proof}

\section{Two congruences with harmonic numbers}\label{harmoniccor}
The two truncations yield both congruences in Z.-W.~Sun's
Conjecture~43 \cite[(123), (124)]{Harm}. The coefficient \(5/18\)
in the harmonic weight comes from the two products in \(T_k(x/6)\).

\begin{cor}
For \(p>3\) prime, put \(h=(p-1)/2\) and
\(W_k=\Htwo{2k}-\tfrac5{18}\Htwo k\). Then
\begin{align}
 \sum_{k=0}^h b_k W_k
 &\equiv \frac{p}{36}B_{p-2}(1/3)\pmod{p^2},\label{Whalf}\\
 \sum_{k=0}^{p-1} b_k W_k
 &\equiv-\frac{5p}{24}B_{p-2}(1/3)\pmod{p^2}.\label{Wfull}
\end{align}
\end{cor}

\begin{proof}
For \(0\le k\le h\), the denominators \(2i-1\) and \(6i\)
in the product from Section~\ref{interp} are units for \(1\le i\le k\).
Consequently,
\[
 \begin{aligned}
 (8k+1)T_k(p/6)
 &=b_k\prod_{i=1}^k\frac{1-p^2/(2i-1)^2}
 {1-p^2/(6i)^2}\\
 &\equiv b_k\left(1-p^2\left(
       \sum_{i=1}^k\frac1{(2i-1)^2}-\frac1{36}\Htwo k\right)\right)\\
 &= b_k(1-p^2W_k)\pmod{p^4},
 \end{aligned}
\]
because \(\sum_{i=1}^k(2i-1)^{-2}=\Htwo{2k}-\Htwo k/4\) and
\(1/4+1/36=5/18\). By Lemma~\ref{values}, the sum on the left is
exactly \(\eps p\). Hence
\begin{equation}
 p^2\sum_{k=0}^h b_kW_k\equiv R_p-\eps p\pmod{p^4}.
 \label{relation}
\end{equation}

For \(h<k<p\), exactly one index in \(\Htwo{2k}\) is a multiple
of \(p\), so \(W_k-p^{-2}\in\Z_{(p)}\). Also \(p\mid\binom{2k}{k}\)
because \(p\le 2k<2p\) and \(k<p\). Thus \(b_k\in p^2\Z_{(p)}\),
which makes \(b_kW_k\) integral at \(p\) and gives
\[
 p^2b_kW_k\equiv b_k\pmod{p^4}.
\]
Adding these terms to \eqref{relation} yields
\[
 p^2\sum_{k=0}^{p-1}b_k W_k\equiv S_p-\eps p\pmod{p^4}.
\]
\nopagebreak[3]%
Dividing this congruence and \eqref{relation} by \(p^2\) and using
\(B_{p-2}(1/3)\equiv6U_{p-3}\pmod p\), we see that
\eqref{Whalf} is equivalent to \eqref{halfmain} and
\eqref{Wfull} is equivalent to \eqref{main}.
Theorem~\ref{mainthm} therefore proves both assertions.
\end{proof}
\centerline{\large \bf Acknowledgment of AI Assistance}
\par ChatGPT was used in preparing and checking the paper.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small
\textsc{Zhi-Hong Sun}\\
School of Mathematics and Statistics, Huaiyin Normal University\\
Huaian, Jiangsu 223300, P.R. China\\
\textit{Email}\quad\href{mailto:zhsun@hytc.edu.cn}{\texttt{zhsun@hytc.edu.cn}}\\
\textit{Homepage}\quad\href{https://maths.hytc.edu.cn/szh.htm}{\texttt{https://maths.hytc.edu.cn/szh.htm}}
\end{minipage}
\end{document}